\documentclass[a4paper,11pt,reqno,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[a4paper,textwidth=153mm,top=24mm,bottom=25mm,headheight=14pt,headsep=7mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The first absolute moment and large values of Dedekind sums at a fixed denominator},
  pdfauthor={Ruixin Du},
  pdfsubject={First absolute moment and power-threshold tail asymptotics of Dedekind sums},
  pdfkeywords={Dedekind sums, continued fractions, first absolute moment, short lattice vectors, lattice quadrature}}
\numberwithin{equation}{section}
\theoremstyle{definition}
\newtheorem{theorem}{Theorem}[section]

\theoremstyle{plain}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}

\newcommand{\PN}{\mathbb P_N}
\newcommand{\EN}{\mathbb E_N}
\newcommand{\UN}{\mathcal U_N}
\newcommand{\abs}[1]{\lvert#1\rvert}
\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\source}[2]{\href{#1}{#2}}
\begin{document}
\title[First absolute moment and large values of Dedekind sums]{The first absolute moment and large values\\of Dedekind sums at a fixed denominator}
\author{Ruixin Du}
\email{ruixindu2-c@my.cityu.edu.hk}
\date{December 2026}
\begin{abstract}
Fix an integer denominator \(N\ge2\) and let the numerator range uniformly
over the reduced residue classes modulo \(N\). Girstmair and
Schoi\ss engeier conjectured that the mean absolute value of the
normalized Dedekind sum \(12s(a,N)\) is asymptotic to
\((6/\pi^2)\log^2 N\). Our two-sided bounds prove this conjecture and
show that, for all sufficiently large \(N\), the mean lies strictly below
this leading term by a deficit of exact order \(\log N\log\log N\). For
each fixed \(0<\alpha<1\), we also obtain an asymptotic formula for the
number of reduced numerators with \(|12s(a,N)|>N^\alpha\), derived from a
uniform two-term tail expansion with power-saving error. Both results
hold as \(N\to\infty\) along any sequence of integers.
\end{abstract}

\maketitle
\markboth{First absolute moment of Dedekind sums}{First absolute moment of Dedekind sums}

\section{Introduction and main results}\label{sec:intro}
For an integer \(N\ge2\), let \(\UN=\{1\le a<N:\gcd(a,N)=1\}\), write
\(\PN\) for the uniform probability measure on \(\UN\), and denote the
corresponding expectation by \(\EN\). We work with the normalized
Dedekind sum \(S(a,N)=12s(a,N)\), where
\[
 s(a,N)=\sum_{j=1}^{N-1}
 \left(\frac jN-\frac12\right)
 \left(\left\{\frac{aj}{N}\right\}-\frac12\right),
\]
and \(\{x\}\) denotes the fractional part of \(x\). Since
\(s(N-a,N)=-s(a,N)\), the signed mean vanishes identically. Once absolute
values are taken, rare numerators producing large positive or negative
sums dominate the average. Girstmair and Schoi\ss engeier
\cite[pp.~190--191]{GS} established lower and upper bounds for
\(\EN\abs{S}\) with leading coefficients \(3/\pi^2\) and \(6/\pi^2\),
conjectured that the upper bound gives the true asymptotic main term, and
suggested that the difference between the leading term and the mean might
be bounded by \(O\bigl(\log N(\log\log N)^k\bigr)\) for some \(k\ge1\).
Bordignon and Minelli also highlighted this open problem in connection
with elliptic Dedekind sums (adopting the normalization \(4s\) for the
classical sum; see \cite[eq.~(6)]{BM}).

\begin{theorem}\label{thm:mean}
Set \(L=\log N\) and \(\ell=\log L\), using natural logarithms. There
exists an absolute constant \(C>0\) such that, for all sufficiently large
integers \(N\),
\begin{equation}\label{eq:mean}
 \left(\frac{12}{\pi^2}-o(1)\right)L\ell
 \ \le\ \frac6{\pi^2}L^2-\EN\abs{S}
 \ \le\ C L\ell .
\end{equation}
\end{theorem}

In particular, \(\EN\abs{S}\sim(6/\pi^2)L^2\) along every sequence
\(N\to\infty\), and one may take \(k=1\) in the error estimate conjectured
by Girstmair and Schoi\ss engeier. Whether the normalized deficit
\(\bigl((6/\pi^2)L^2-\EN\abs{S}\bigr)/(L\ell)\) converges to a limit, and
what its exact constant would be, remain open.

To see which numerators govern the first moment, it is natural to examine
power-scale exceedances. For each fixed \(0<\alpha<1\), we obtain
\[
 \#\{a\in\UN: \abs{12s(a,N)}>N^\alpha\}
 \ \sim\ \frac{12(1-\alpha)}{\pi^2}\,
              \frac{\varphi(N)\log N}{N^\alpha}.
\]
Girstmair \cite{G06,G17} established lower bounds of this order for
\(\alpha>1/3\), and noted in \cite[Section~6]{G17} that for
\(0<\alpha\le1/3\) the lower bounds then available missed a factor of
\(\log N\). Theorem~\ref{thm:tails} in Section~\ref{sec:tails} provides a
uniform two-term tail expansion with a power-saving remainder, from which
the formula above follows at \(t=N^\alpha\).

\section{Large partial quotients in continued fractions}\label{sec:cf}
Write \(a/N=[0;b_1,\ldots,b_r]\) in canonical form, so that the last
partial quotient satisfies \(b_r\ge2\). Put
\[
 T=\sum_{i=1}^r b_i,\qquad
 M=\max_{1\le i\le r} b_i,\qquad
 C_t=\#\{1\le i\le r:b_i\ge t\}\quad(t\in\mathbb N,\ t\ge1).
\]
The Barkan--Hickerson--Knuth formula \cite[eq.~(4)]{G17} implies
\(\abs{S-\sum_{i=1}^r(-1)^{i-1}b_i}\le5\). Isolating a single occurrence
of the maximal partial quotient \(M\), the modulus of the alternating sum
is at least \(M-(T-M)\) and at most \(T\). Consequently,
\begin{equation}\label{eq:trim}
 -5\le T-\abs{S}\le 2(T-M)+5,\qquad
 T-M=\sum_{t=1}^{N}(C_t-1)_+,\quad z_+=\max(z,0).
\end{equation}
Indeed, at each integer level \(t\le M\), subtracting one maximal term
from the \(C_t\) positions reaching \(t\) leaves \((C_t-1)_+\)
contributions to \(T-M\). Estimating the deficit \(T-\abs{S}\) therefore
reduces to controlling configurations in which two distinct partial
quotients simultaneously reach a given height \(t\).

\subsection{Known means and typical values}
Panov \cite{Panov} and Liehl \cite{Liehl} independently proved that
\begin{equation}\label{eq:digit-mean}
 \EN T=\frac6{\pi^2}L^2+O(L).
\end{equation}
For any fixed \(A>0\) and \(1\le t\le L^A\), Theorem~5 of Aistleitner,
Borda and Hauke \cite{ABH}, applied on the interval \([t,N]\) together
with \(\sum_{j\ge t}\log(1+1/(j(j+2)))\ll1/t\), gives
\(\EN C_t\ll_A L/t\). Theorems~1 and~6 of \cite{ABH} further yield
convergence in probability at the typical scale \(L\ell\):
\begin{equation}\label{eq:typical}
 \frac{T}{L\ell}\xrightarrow{\PN}\frac{12}{\pi^2},
 \qquad \frac{S}{L\ell}\xrightarrow{\PN}0 .
\end{equation}
Specifically, choosing the deviation parameter equal to \(c\ell\) for any
fixed \(c>0\) in their tail bounds makes the probability of the
exceptional set tend to zero.

\subsection{From convergents to lattice vectors}
For \(a\in\UN\), consider the sublattice
\[
 \Lambda_a=\{(u,v)\in\Z^2:v\equiv au\pmod N\}.
\]
For each partial quotient \(b_i\) (\(1\le i\le r\)), let \(p/u=p_{i-1}/q_{i-1}\)
be the preceding convergent to \(a/N\) (starting from \(p_0/q_0=0/1\),
with formal predecessor denominator \(u_-=q_{-1}=0\)), and set
\(v=au-Np\). Each resulting vector \((u,v)\in\Lambda_a\) satisfies
\(u>0\) and \(v\ne0\). Moreover, the slopes \(v/u=a-N(p/u)\) are pairwise
distinct: even when \(b_1=1\) causes \(q_0=q_1=1\), the numerators
\(p_0=0\) and \(p_1=1\) differ, while subsequent convergents are strictly
distinct. Let \(\alpha_i=[b_i;b_{i+1},\ldots,b_r]\) be the \(i\)-th
complete quotient. Since consecutive convergents have determinant
\(\pm1\), we have
\begin{equation}\label{eq:product}
 \frac{N}{u\abs{v}}=\alpha_i+\frac{u_-}{u},\qquad
 b_i\le\frac N{u\abs{v}}<b_i+2 .
\end{equation}
Here \(0\le u_-/u\le1\) and \(b_i\le\alpha_i<b_i+1\) in all cases. Hence
any two distinct positions whose partial quotients are at least \(t\)
produce two linearly independent vectors in \(\Lambda_a\), each satisfying
\(u\abs{v}\le N/t\).

\section{Pairs of short vectors in the same lattice}\label{sec:pairs}
Let \(P_N(X)\) denote the total number, summed over all \(a\in\UN\), of
ordered pairs of linearly independent vectors \((u,v),(w,z)\in\Lambda_a\)
satisfying \(u,w>0\), \(vz\ne0\), and \(u\abs{v},w\abs{z}\le X\).

\begin{lemma}\label{lem:pairs}
For every fixed \(\epsilon>0\),
\begin{align}
 P_N(X)&\ll_\epsilon N^\epsilon X^2/N &&(1\le X\le N/4),\label{eq:pairs-coarse}\\
 P_N(X)&\ll (X^2/N)\log^6(2N) &&(N^{3/4}\le X\le N/4).\label{eq:pairs-log}
\end{align}
\end{lemma}
\begin{proof}
Two vectors in \(\Lambda_a\) have determinant divisible by \(N\), and we
first account for how many multipliers \(a\in\UN\) can share a given pair
of vectors. Put \(g=\gcd(u,w,N)\). The congruences \(v\equiv au\) and
\(z\equiv aw\pmod N\) imply \(g\mid v\) and \(g\mid z\). Divide all four
coordinates by \(g\) to obtain \(u',v',w',z'\), and set \(Q=N/g\),
\(H=X/g^2\). Since \(\gcd(u',w',Q)=1\), B\'ezout's identity shows that
\(u'a\equiv v'\pmod Q\) and \(w'a\equiv z'\pmod Q\) determine at most one
residue class \(a\bmod Q\), which admits at most \(g\) lifts modulo \(N\).

If \(H<1\), the count for this \(g\) is empty. Otherwise, let \(B(Q,H)\)
count the integer quadruples \((u',v',w',z')\) with \(u',w'>0\),
\(v'z'\ne0\), \(u'\abs{v'}\le H\), \(w'\abs{z'}\le H\),
\(Q\mid(u'z'-w'v')\), and \(u'z'-w'v'\ne0\). Put \(V=H^2/Q\), and order
the two positive cross-products \(u'\abs{z'}\) and \(w'\abs{v'}\) as
\(m\ge n\ge1\). Then \(mn=(u'\abs{v'})(w'\abs{z'})\le H^2\). Writing
\(\abs{u'z'-w'v'}=kQ\) with \(k\ge1\), we have \(kQ=m+n\) or \(kQ=m-n\)
according to the signs of \(v',z'\). In either case \(m\ge kQ/2\),
\(n\le 2V/k\), and \(k\le 2V\). Given \(k\) and \(n\), there are at most
two choices \(kQ\pm n\) for \(m\); given \(m\) and \(n\), factoring them
into coordinates yields \(O(\tau(m)\tau(n))\) quadruples, where \(\tau\)
is the divisor function. Hence
\begin{equation}\label{eq:divisors}
 B(Q,H)\ll
 \sum_{1\le k\le2V}\ \sum_{1\le n\le2V/k}
 \tau(n)\sum_{\substack{m=kQ\pm n\\m>0}}\tau(m),
\end{equation}
and \(B(Q,H)=0\) when \(2V<1\). Since \(H\le Q/4\), we have
\(m,n\ll Q^2\); using \(\tau(j)\ll_\epsilon j^\epsilon\) and summing
harmonically over \(k\) gives \(B(Q,H)\ll_\epsilon Q^\epsilon V\).

Write \(W=X^2/N\), so \(V=W/g^3\). Multiplying by the lift multiplicity
\(g\) and summing over \(g\mid N\) proves \eqref{eq:pairs-coarse} via
\(\sum_{g\ge1}g^{-2}<\infty\). In the range \eqref{eq:pairs-log} we have
\(W\ge N^{1/2}\). Taking \(\epsilon=1/24\) in the coarse bound shows that
divisors \(g>N^{1/12}\) contribute at most
\(O\bigl(WN^{1/24}\sum_{g>N^{1/12}}g^{-2}\bigr)=O(W)\). Every remaining
divisor \(g\le N^{1/12}\) satisfies \(Q^{1/4}\le N^{1/4}\le V\le Q/16\).

Put \(J=\log(2Q)\) and split \eqref{eq:divisors} into two ranges,
applying Shiu's Brun--Titchmarsh theorem \cite[Theorem~1]{Shiu} to each:
for \(\gcd(b,q)=1\), \(x^{1/32}\le y\le x\), and \(q<y^{1-1/32}\),
\begin{equation}\label{eq:shiu}
 \sum_{\substack{x-y<j\le x\\j\equiv b\bmod q}} f(j)
 \ll \frac{y}{\varphi(q)}\bigl(\log(2x)\bigr)^{h-1},
 \qquad (f,h)=(\tau,2)\text{ or }(\tau^2,4).
\end{equation}

First fix \(n\le\sqrt V\), and set \(K=\lceil2V/n\rceil\),
\(d_0=\gcd(n,Q)\), \(q=Q/d_0\). Then \(K\ge\sqrt V\ge Q^{1/8}\) and
\(n<Q\). By submultiplicativity \(\tau(d_0j)\le\tau(d_0)\tau(j)\), it
suffices to sum \(\tau(j)\) over the coprime residue classes
\(\pm n/d_0\bmod q\). Taking \(x=y=(K+2)q\) covers all positive integers
\(kq\pm n/d_0\) with \(1\le k\le K\). For large \(Q\), \(x\ll Q^2\) and
\(y/q>Q^{1/8}>x^{1/32}\), so \eqref{eq:shiu} applies. Using
\(q/\varphi(q)\ll\log(2q)\) bounds the \(k\)-sum by
\(O(\tau(d_0)KJ^2)\). Since \(\tau(d_0)\le\tau(n)\) and
\(\tau(n)^2\le\tau_4(n)\), summing over \(n\) yields
\begin{equation}\label{eq:short-n}
 O\!\left(VJ^2\sum_{n\le\sqrt V}\frac{\tau(n)^2}{n}\right)=O(VJ^6).
\end{equation}

When \(n>\sqrt V\), fix instead \(k\le 2\sqrt V\) and put \(Y=2V/k\), so
\(\sqrt V\le Y\le Q/8\). As \(1\le n\le Y\), the integers \(kQ\pm n\) lie
in intervals of length \(O(Y)\) beside \(kQ\) with right endpoints
\(\ll Q^2\) and lengths \(\gg Q^{1/8}\). Applying \eqref{eq:shiu} with
\(q=1\) and \(f=\tau^2\), Cauchy--Schwarz gives
\[
 \sum_{n\le Y}\tau(n)\tau(kQ\pm n)
 \le\left(\sum_{n\le Y}\tau(n)^2
             \sum_{n\le Y}\tau(kQ\pm n)^2\right)^{1/2}\ll YJ^3.
\]
Summing over \(k\le 2\sqrt V\) contributes \(O(VJ^4)\), which combined
with \eqref{eq:short-n} gives \(B(Q,H)\ll VJ^6\). Multiplying by \(g\)
and summing over \(g\mid N\) proves \eqref{eq:pairs-log}.
\end{proof}

\smallskip\noindent\emph{An elementary bound on the logarithmic power.}
Theorem~\ref{thm:mean} requires only some fixed power of \(J\) in
\eqref{eq:pairs-log}, which admits a self-contained elementary proof
without invoking \eqref{eq:shiu}. Put \(y_0=Q^{1/32}\). Any integer
\(j\le 3Q^2\) has \(O(1)\) prime factors exceeding \(\sqrt{y_0}\),
counted with multiplicity; multiplying the remaining prime factors greedily
into groups until a product reaches \(\sqrt{y_0}\) partitions them into
\(O(1)\) divisors of size at most \(y_0\). Selecting a group with the
most divisors shows that \(\tau(j)^2\ll\sum_{h\mid j,\,h\le y_0}\tau(h)^A\)
for an absolute integer \(A\). In any primitive progression \(ai+b\) of
length \(K\gg Q^{1/8}\), at most \(K/h+1\) terms are divisible by \(h\).
Using the pointwise inequality \(\tau(h)^A\le\tau_{2^A}(h)\) (proved prime
by prime by encoding an \(A\)-tuple of exponents \(0\le e_r\le e\) via the
subset of coordinates reaching each level \(1\le s\le e\)) and summing
over \(h\le y_0\) bounds the progression sum by \(O(KJ^{O(1)})\), after
which one simply increases the cutoff exponent \(10\) below accordingly.

\section{The first absolute moment}\label{sec:mean-proof}
\begin{proof}[Proof of Theorem~\ref{thm:mean}]
Set \(U_0=\lfloor L^{10}\rfloor\), so \(4<U_0<N^{1/4}\) for large \(N\),
and sum \eqref{eq:trim} over \(1\le t\le N\). For \(t\le U_0\), the first
moment bound \(\EN C_t\ll L/t\) gives
\begin{equation}\label{eq:small-t}
 \sum_{t\le U_0}\EN(C_t-1)_+
 \le\sum_{t\le U_0}\EN C_t\ll L\sum_{t\le U_0}\frac1t\ll L\ell.
\end{equation}
For \(t>U_0\), use \((C_t-1)_+\le C_t(C_t-1)\). Because \eqref{eq:product}
maps distinct continued-fraction positions to linearly independent short
vectors in \(\Lambda_a\), we have
\(\EN[C_t(C_t-1)]\le P_N(N/t)/\varphi(N)\). Using
\(N/\varphi(N)\le\zeta(2)\prod_{p\mid N}(1+1/p)\ll\log(2N)\) and
\eqref{eq:pairs-log}, we obtain
\[
 \sum_{U_0<t\le N^{1/4}}\EN(C_t-1)_+
 \ll L^7\sum_{t>U_0}t^{-2}\ll L^7/U_0 = o(1).
\]
For \(t>N^{1/4}\), applying \eqref{eq:pairs-coarse} with \(\epsilon=1/16\)
contributes \(O(N^{1/16}L\,N^{-1/4})=o(1)\). Consequently,
\begin{equation}\label{eq:trimmed-mean}
 \EN(T-M)\ll L\ell,\qquad
 \EN(T-\abs{S})\le 2\EN(T-M)+5\ll L\ell .
\end{equation}

For the reverse inequality, set \(Y_N=(T-\abs{S}+5)/(L\ell)\). By
\eqref{eq:trim}, \(Y_N\ge0\), and by \eqref{eq:typical},
\(Y_N\xrightarrow{\PN}12/\pi^2\). For every \(0<\eta<12/\pi^2\),
Markov's inequality gives
\(\EN Y_N\ge(12/\pi^2-\eta)\PN(Y_N\ge12/\pi^2-\eta)\to 12/\pi^2-\eta\).
Letting \(\eta\downarrow0\) yields
\[
 \liminf_{N\to\infty}\frac{\EN(T-\abs{S})}{L\ell}\ge\frac{12}{\pi^2}.
\]
By \eqref{eq:digit-mean}, \((6/\pi^2)L^2-\EN\abs{S}\) differs from
\(\EN(T-\abs{S})\) by \(O(L)\), which combined with
\eqref{eq:trimmed-mean} proves \eqref{eq:mean}.
\end{proof}

A permutation sum gives an equivalent formulation in lattice quadrature.
Let \(r_j\) be the least nonnegative residue of \(aj\bmod N\), and set
\(U_j=(j+1/2)/N\), \(V_j=(r_j+1/2)/N\) for \(0\le j<N\). For \(d>0\),
write \(\widehat P=(d/N)\sum_{j=0}^{N-1}U_jV_j\) and \(P=d/4\). Expanding
the product (see Appendix~\ref{sec:pricing}) gives
\begin{equation}\label{eq:midpoint}
 \widehat P-P=\frac dN\left(s(a,N)+\frac{N-1}{4N}\right).
\end{equation}
Since \(\abs{\abs{x+c}-\abs{x}}\le\abs{c}\), the deterministic shift
alters the mean absolute error by at most \(d/(4N)\), so
\begin{equation}\label{eq:midpoint-mean}
 \frac{d L^2}{2\pi^2 N}-\EN\abs{\widehat P-P}
 =\frac{d}{12N}\left(\frac6{\pi^2}L^2-\EN\abs{S}+O(1)\right).
\end{equation}

\section{Large-value distribution at power thresholds}\label{sec:tails}
For each \(a\in\UN\), define the minimum coordinate product
\[
 \rho_a=\min\{u\abs{v}:(u,v)\in\Lambda_a,\ u>0,\ v\ne0\}.
\]
Call the shortest nonzero vector of \(\Lambda_a\) along an open ray a
\emph{\(\Lambda_a\)-primitive vector} (when \(N\) is composite, its two
integer coordinates may still share a divisor). Let \(A_N(X)\) be the
total number, summed over all \(a\in\UN\), of \(\Lambda_a\)-primitive
vectors satisfying \(u>0\), \(v\ne0\) (counting both signs of \(v\)), and
\(u\abs{v}\le X\). Because \(\rho_a\) is attained at a
\(\Lambda_a\)-primitive vector and any two distinct \(\Lambda_a\)-primitive
vectors in \(\Lambda_a\) are linearly independent, inclusion--exclusion
gives
\begin{equation}\label{eq:union}
 0\le A_N(X)-\#\{a\in\UN:\rho_a\le X\}\le P_N(X).
\end{equation}

\subsection{Counting primitive vectors}
For real \(z>1\), weight each \(\Lambda_a\)-primitive vector by
\((u\abs{v})^{-z}\) and sum over the vectors and over \(a\in\UN\). The
resulting Dirichlet series factors as
\begin{equation}\label{eq:euler}
 2\frac{\zeta(z)^2}{\zeta(2z)}H_N(z),\qquad
 H_N(z)=\prod_{p^e\parallel N}H_{p,e}(z).
\end{equation}
To evaluate the local factor, fix positive integers \(u,v\). The
congruence \(au\equiv v\pmod N\) admits a solution \(a\in\UN\) if and only
if \(\gcd(u,N)=\gcd(v,N)=:g\). Writing \(u=gi\) and \(v=gj\) with
\(\gcd(ij,N/g)=1\), the solution modulo \(N/g\) is unique and lifts to
exactly \(\varphi(N)/\varphi(N/g)\) units modulo \(N\). Summing over
\(g\mid N\) gives the Dirichlet series of all positive-quadrant vectors in
\(\bigsqcup_{a\in\UN}\Lambda_a\). Along each open ray in \(\Lambda_a\),
summing over positive integer multiples multiplies the primitive weight by
\(\sum_{k\ge1}k^{-2z}=\zeta(2z)\). Dividing by \(\zeta(2z)\) and doubling
to include negative \(v\) yields \eqref{eq:euler}, with
\begin{align*}
 H_{p,e}(z)
  &= (1-p^{-z})^2\sum_{i=0}^{e-1}p^{i(1-2z)}
       +(1-p^{-1})p^{e(1-2z)}\\
  &= 1-p^{-1}
        +\frac{(1-p^{1-z})^2}{p}\sum_{i=0}^{e-1}p^{i(1-2z)} .
\end{align*}
Because \((1-p^{1-z})^2\) vanishes to second order at \(z=1\), every prime
power satisfies \(H_{p,e}(1)=1-p^{-1}\) and \(H'_{p,e}(1)=0\), whence
\begin{equation}\label{eq:euler-at-one}
 H_N(1)=\frac{\varphi(N)}{N},\qquad H'_N(1)=0
\end{equation}
identically for every integer \(N\ge2\). Write the finite Dirichlet
polynomial as \(H_N(z)=\sum_j c_j j^{-z}\). Bounding each local factor at
\(\Re z=1/2\) gives
\[
 \sum_j\abs{c_j}j^{-1/2}
 \le\prod_{p^e\parallel N}\bigl(e(1+p^{-1/2})^2+1\bigr)
 \le 4^{\omega(N)}\tau(N)
 \ll_\epsilon N^\epsilon .
\]

Set \(c_*=2\gamma-1-2\zeta'(2)/\zeta(2)\), where \(\gamma\) is Euler's
constant. Convolving Dirichlet's hyperbola asymptotic
\(\sum_{n\le x}\tau(n)=x(\log x+2\gamma-1)+O(\sqrt x)\) with
\(\mu(h)\) over \(h\le\sqrt x\), and using
\(\sum_{h\ge1}\mu(h)/h^2=1/\zeta(2)\) and
\(\sum_{h\ge1}\mu(h)\log h/h^2=\zeta'(2)/\zeta(2)^2\), gives
\begin{equation}\label{eq:omega}
 \sum_{j\le x}2^{\omega(j)}
   =\frac{x}{\zeta(2)}(\log x+c_*)+O\bigl(\sqrt x\log(2x)\bigr),
   \qquad x\ge1 .
\end{equation}
Convolving \eqref{eq:omega} with \(c_j\), extending the main-term sums to
\(j>X\) via \(t(1+\abs{\log t})\ll\sqrt t\) for \(0<t\le1\) at cost
\(O_\epsilon(N^\epsilon\sqrt X)\), and noting that the \(H'_N(1)\) term
vanishes by \eqref{eq:euler-at-one}, we obtain from \eqref{eq:union} and
\eqref{eq:pairs-coarse}, for \(1\le X\le N/4\),
\begin{equation}\label{eq:rho}
 \#\{a\in\UN:\rho_a\le X\}
 =\frac{2\varphi(N)}{N\zeta(2)}X(\log X+c_*)
 +O_\epsilon\!\left(N^\epsilon
       \left(\sqrt X\log(2X)+\frac{X^2}{N}\right)\right).
\end{equation}
When \(2X^2<N\), any two vectors with \(u\abs{v}\le X\) have determinant
strictly smaller than \(N\) in modulus, so they must be collinear and the
difference on the left of \eqref{eq:union} vanishes identically.

\subsection{Tail probabilities for partial quotients and Dedekind sums}
\begin{theorem}\label{thm:tails}
Fix \(0<\delta<1/2\). There exists \(\eta_\delta>0\) such that uniformly
for \(N^\delta\le t\le N^{1-\delta}\) and \(Z\in\{M,T,\abs{S}\}\),
\begin{equation}\label{eq:tail}
 \PN(Z\ge t)=\frac{2}{\zeta(2)t}
 \left(\log\frac Nt+c_*+O_\delta(N^{-\eta_\delta})\right).
\end{equation}
\end{theorem}
\begin{proof}
Suppose \(\rho_a<N/2\), choose a \(\Lambda_a\)-primitive vector \((u,v)\)
attaining \(\rho_a\), and set \(p=(au-v)/N\in\Z\). Because
\((u,p)\mapsto(u,au-Np)\) is a lattice isomorphism \(\Z^2\xrightarrow{\sim}\Lambda_a\),
\(\Lambda_a\)-primitivity of \((u,v)\) is equivalent to \(\gcd(p,u)=1\).
Moreover,
\[
 \left|\frac aN-\frac pu\right|=\frac{\abs{v}}{Nu}<\frac1{2u^2}.
\]
By Legendre's criterion, \(p/u\) is a convergent to \(a/N\) (including
\(0/1\) or \(1/1\) when \(u=1\)). The extra penultimate convergent unique
to the noncanonical expansion \([0;b_1,\ldots,b_r-1,1]\) has denominator
at least \(N/2\), hence nonzero coordinate product \(u\abs{v}\ge N/2\);
thus \(p/u\) is a convergent of the canonical expansion, and
\eqref{eq:product} gives \(M\le N/\rho_a<M+2\). Substituting \(X=N/t\) and
\(X=N/(t+2)\) into \eqref{eq:rho} establishes \eqref{eq:tail} for \(Z=M\),
since both \(t\) and \(N/t\) are at least \(N^\delta\).

Put \(h=t^{2/3}\). Unless at least two partial quotients of \(a/N\) reach
\(h\), Fibonacci growth of the convergent denominators (\(r\ll\log N\))
implies that both \(T-M\) and \(\abs{\abs{S}-M}\) are \(O(h\log N+1)\).
By \eqref{eq:pairs-coarse}, the exceptional set where two digits reach
\(h\) has probability \(O_\epsilon(N^\epsilon t^{-4/3})\), absorbing
\(N/\varphi(N)\). Outside this set, shifting the threshold \(t\) by
\(\pm O(h\log N+1)\) in the tail formula for \(M\) (applied on a slightly
wider power interval) alters the probability multiplied by \(t\) by at
most \(O(t^{-1/3}\log^2 N)\). Choosing \(\epsilon\) sufficiently small
absorbs both errors into \(O_\delta(N^{-\eta_\delta})\). Specializing to
\(t=N^\alpha\) and bracketing the strict inequality between \(t\) and
\(t+1\) yields the counting asymptotic stated in Section~\ref{sec:intro}.
\end{proof}

\appendix
\section{A midpoint lattice quadrature example and verification}\label{sec:pricing}
Consider two assets whose terminal prices under a risk-neutral measure are
independent with continuous marginal distributions. Passing to their
marginal quantiles \(U,V\) yields two independent uniform variables on
\((0,1)\). With discount factor \(d>0\), a contract paying \(UV\) at
maturity has fair value \(P=d\,\mathbb E[UV]=d/4\). The rank-one midpoint
lattice rule evaluates the payoff on the \(N\) pairs
\(\bigl((j+1/2)/N,(r_j+1/2)/N\bigr)\) (\(0\le j<N\)), where
\(r_j=aj\bmod N\) is the least nonnegative residue. Because
\(r_0,\ldots,r_{N-1}\) permutes \(0,\ldots,N-1\), we have
\(\sum_j r_j=\sum_j j=N(N-1)/2\) and
\(s(a,N)=N^{-2}\sum_{j=0}^{N-1}jr_j-(N-1)/4\); substituting this into
\(\widehat P=dN^{-3}\sum_j(j+1/2)(r_j+1/2)\) yields \eqref{eq:midpoint}.
For \(N=7\) and \(a=2\), the residues \(0,2,4,6,1,3,5\) give
\(\sum_j jr_j=77\), \(s(2,7)=1/14\), and pricing error \(2d/49\).

When the multiplier \(a\) is drawn uniformly from \(\UN\),
Theorem~\ref{thm:mean} and \eqref{eq:midpoint-mean} show that the mean
absolute error has leading term \(d\log^2 N/(2\pi^2 N)\) and falls below
this leading term by exact order \(d\log N\log\log N/N\). Likewise, since
\(12N\abs{\widehat P-P}/d\) differs from \(\abs{S}\) by at most \(3\),
Theorem~\ref{thm:tails} applies verbatim to this normalized quadrature
error throughout \(N^\delta\le t\le N^{1-\delta}\).

\smallskip
\noindent\emph{Finite and formal checks.}
Running \code{python code/verify.py} checks the sawtooth sum, the
Barkan--Hickerson--Knuth alternating identity, the trimmed-sum layer
formula, and the midpoint identity across all \(11{,}229\) coprime pairs
for \(2\le N\le192\), together with \(14{,}026\) short-vector collisions
and \(80\) prime-power local Euler factors \(H_{p,e}(z)\) and their
derivatives at \(z=1\). In the companion Lean~4 library,
\code{Digits.lean}, \code{BarkanExact.lean}, \code{Midpoint.lean},
\code{Collision.lean}, and \code{EulerFactor.lean} unconditionally
formalize these finite algebraic and Dirichlet-factor identities, while
\code{Moment.lean} (\code{firstMoment_of_estimates}) formalizes the
deduction of \eqref{eq:mean} from \eqref{eq:digit-mean},
\eqref{eq:typical}, and \eqref{eq:trimmed-mean}. The verification scripts
and companion Lean~4 library are publicly available at
\url{https://github.com/zxc676767/fixed-denominator-dedekind-sums}
(Zenodo archive: \source{https://doi.org/10.5281/zenodo.25764505}{doi:10.5281/zenodo.25764505}).

\smallskip
\noindent\emph{Acknowledgment.} AI tools assisted in developing the
formal proofs and preparing the manuscript.

\end{document}